\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.89]{helvet}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{101010}
\definecolor{charcoal}{HTML}{262626}
\definecolor{slate}{HTML}{474747}
\hypersetup{pdftitle={Large simple primes in elliptic denominators},
 pdfauthor={Mack Grenfell},pdfsubject={Orders of reduction on rational elliptic curves},
 linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\fq}{\mathfrak q}

\newcommand{\eps}{\varepsilon}
\newcommand{\hh}{\widehat h}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Nm}{\mathrm N}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\acroot}{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14}
\begin{document}
\color{ink}\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
\renewcommand{\sfdefault}{lmss}
{\fontsize{23}{27}\selectfont\bfseries\color[HTML]{111111}Large simple primes in\\elliptic denominators\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 16 December 2026}\par}
\endgroup\vspace{10pt}
\noindent
\begingroup\small\textbf{Abstract.}
On a scaling-minimal integral short Weierstrass equation over $\Q$,
let $P$ be a rational point of infinite order. Write $B_n^2$ for the
reduced denominator of $x(nP)$. We study primes that first occur
at $n$ and divide $B_n$ exactly once. At every sufficiently large
square or cube index, primes above $n^{5/2-\eps}$ or $n^{8/3-\eps}$,
respectively, carry asymptotically the full primitive logarithmic weight,
uniformly in the curve and point. For any $F(n)\to\infty$ with
$F(n)=n^{o(1)}$, the cutoff $n^2F(n)$ works on one density-one set
for all curves and points. For fixed rational $j$ we obtain
$n^{3-\eps}$ at almost every index, and for complex multiplication
at every large index. In the latter case ordinary primes above
$n^{4-\eps}$ carry a prescribed share on suitable progressions.
We use three results of Alpöge, Anonymous and Claude.\par\endgroup

\section{A common set of indices}
Take a nonsingular curve $E:y^2=x^3+Ax+B$ over $\Q$, with $A,B\in\Z$
and no prime $p$ satisfying both $p^4\mid A$ and $p^6\mid B$.
Write $\Delta=-16(4A^3+27B^2)$. For a nontorsion $P\in E(\Q)$ put
\[
 x(nP)=a_n/B_n^2,\qquad (a_n,B_n)=1,\quad B_n>0,\qquad
 H=\hh(P)=\tfrac12\lim_{k\to\infty}4^{-k}h(x(2^kP)).
\]
Here $h$ is absolute logarithmic height. We count a prime if $p\nmid6\Delta$,
the reduction of $P$ has order $n$ and $v_p(B_n)=1$.
Thus $p$ first occurs at $n$ and its exponent in the denominator of
$x(nP)$ is two. Let $S_n$ be the sum of $\log p$ over these primes
and $S_n(p>X)$ its restriction. Denote Jordan's totient by
$J_2(n)=n^2\prod_{\ell\mid n}(1-\ell^{-2})$.
Throughout, $\eps>0$ is fixed. The external results and their precise
roles are recorded in Section~\ref{sec:inputs}.

\begin{theorem}\label{thm:main}
Fix $j\in\Q$ and $0<\eps<1$. Outside at most $N^{1-\eps+o(1)}$ integers
$n\in[N,2N)$, uniformly over all $E$ with $j(E)=j$ and all such $P$,
\[
 S_n(p>n^{3-\eps})=(1+o(1))J_2(n)H .
\]
There is also a single set of indices, independent of $j$ and $\eps$,
on which this holds for each fixed $j,\eps$ as $n\to\infty$. The omitted indices have
finite reciprocal sum.

For non-CM $j$ and each positive $G(n)\to\infty$, the same asymptotic
holds on a set of natural density one depending on $j,G$ with cutoff
$n^3/((\log\log n)^{5/2}G(n))$.
\end{theorem}

\noindent
In all three statements one may choose the curve and point after
seeing a retained index. Theorem~\ref{thm:divisor} allows even $j$ to vary. For $0<\alpha<1$, at indices with a divisor
$n^{\alpha+o(1)}$ it gives the cutoff $n^{\min(2+\alpha,4-2\alpha)-\eps}$
with no exceptional indices.
Corollary~\ref{cor:all} gives $n^{12/5-\eps}$ on a set of density
$1+\log(4/5)$ simultaneously for all curves.

\newpage
\section{Two scales for complex multiplication}
At good primes $p>3$ an elliptic curve has either ordinary or
supersingular reduction. Use superscripts $\mathrm{ord}$ and $\mathrm{ss}$
for these restrictions. In this section $j$ is a fixed rational CM
invariant, $K$ is its imaginary quadratic field, and $f$ is the conductor
of its endomorphism order in $\OO_K$. These results use only the cubic inequality among the three inputs.

\begin{theorem}\label{thm:cm}
For every positive $G(n)\to\infty$, uniformly in $E,P$ at this $j$,
\[
 S_n^{\mathrm{ord}}\left(p>\frac{n^4 H}{(\log n)^{G(n)}}\right)
 +S_n^{\mathrm{ss}}\left(p>\frac{n^2\varphi(n)H}{G(n)}\right)
  =(1+o(1))J_2(n)H .
\]
For each such $G$ there is a set of natural density one independent
of $E,P$ on which both cutoffs may be replaced by
$n^4H/G(n)$ and $n^3H/G(n)$, respectively.
In particular the first conclusion of Theorem~\ref{thm:main} holds
at every sufficiently large $n$.
\end{theorem}

\begin{theorem}\label{thm:force}
For $G$ as above, let $D$ be a fixed squarefree product of odd primes split in $K$ and
coprime to $f$. As $n$ tends to infinity through multiples of $D$,
\[
 S_n^{\mathrm{ord}}\left(p>\frac{n^4H}{(\log n)^{G(n)}}\right)
 \ \ge\ \left(1-\prod_{\ell\mid D}\frac{\ell-1}{\ell+1}-o(1)\right)J_2(n)H .
\]
For every $\delta>0$ one can choose $D$ so that the displayed proportion
exceeds $1-\delta$ for every sufficiently large multiple, uniformly in $E,P$.
\end{theorem}

\noindent
For example, at $j=1728$ the prime $5$ splits in $\Q(i)$.
Taking $D=5$ and $G(n)=\log\log(3n)$ gives, at every sufficiently
large multiple of five, at least
$1/3-o(1)$ of the main term above $n^{4-\eps}$.

\subsection*{Comparison with prior work}
Streng~\cite[Proposition 1.3]{Str} gives the Jordan main term with
multiplicities for fixed data. Yaroslav~\cite[Theorem 1 and Corollary 2]{Ya}
gives $S_n\sim J_2(n)H$ uniformly under bounded-degree truncated Vojta,
with translate zero and $S=\{2,3\}$. We rederive this to impose size
cuts. K\"uhn and M\"uller~\cite[Conjecture 1.1 and Theorem 1.3]{KM}
deduce a fixed-curve radical estimate from uniform $abc$ over number
fields. Akbary and Yazdani~\cite[Theorem 1.9]{AY} obtain the cubic
exponent for the largest factor for fixed data at $j=0,1728$ under
rational $abc$. The uniform primitive divisor theorem of~\cite{AAC}
gives existence without a size cut.

For fixed CM data, under the respective height hypotheses of
Sections 10--11, Pineda Montoya~\cite{PM} proves
exact-ideal weights, quartic-scale witnesses and results on prescribed
multiples, including simultaneous bounds as the torsion level varies.
Section~\ref{sec:force} discusses the overlap. Our CM estimates control
the aggregate ordinary weight below a single cutoff at each index,
uniformly in the twist and point.

\newpage
\section{A uniform denominator estimate}\label{sec:mass}
Write $L=\log\max(2,|A|,|B|)$ and $F(a,b)=a^3+Aab^2+Bb^3$.
The uniform polynomial radical theorem of Alpöge, Anonymous and
Claude~\cite[project 05]{AAC} gives the following inequality for
all nonsingular integral short cubics, without a minimality restriction.
For every $0<\eta<1$ and coprime integers $a,b$ with $bF(a,b)\ne0$,
\begin{equation}\tag{H}\label{eq:hyp}
 (2-\eta)\log\max(|a|,|b|)
 \le \log\rad |bF(a,b)|+C_\eta L .
\end{equation}
Here $C_\eta$ depends only on $\eta$. The radical counts each prime
once. Section~\ref{sec:inputs} gives the specialization with constants.
The qualitative bound follows also from OpenAI~\cite[Theorem B]{OAI}
applied over $\Q$ to the squarefree quartic $YF(X,Y)$. Its coefficient
of $X^3Y$ is one, so both form and argument are primitive.

\begin{lemma}\label{lem:height}
We have $L\ll H$ with an absolute constant.
For any algebraic point $Q\ne O$ one has
$h(x(Q))=2\hh(Q)+O(L)$.
\end{lemma}
\begin{proof}
For $X^3-X$ in~\eqref{eq:hyp} use $a=u$, $b=v$ with $u,v$ positive and coprime.
Removing $|u-v|\le\max(u,v)$ from the radical gives the rational
$abc$ inequality for $u+v$ with arbitrary positive loss in the
exponent. The case $u=v$ is immediate.

Let $U=\max(|4A^3|,|27B^2|)$ and $R=\rad|4A^3+27B^2|$.
For $AB\ne0$, $g=\gcd(4A^3,27B^2)$ divides $R^{13}$ by the
scaling assumption, also at 2 and 3. Apply rational $abc$ after
division by $g$ and rearrangement of signs. Since
$\rad|AB|\le U^{5/6}$, taking $\eta=1/11$ for exponent $11/10$ gives
\[
 U\ll g(6R U^{5/6})^{11/10},\qquad L\ll 1+\log R.
\]
If a coefficient vanishes the latter bound follows directly from
scaling minimality. Outside 2 and 3 the model is minimal since
$c_4=-48A$, $c_6=-864B$. Thus $R\le6\rad|\Delta_{\min}|$.
Also $\log|\Delta_{\min}|\ll L$, so the Szpiro ratio using the
radical of the minimal discriminant is bounded when the latter exceeds
one. The conductor contains every prime of bad reduction, so the conductor version of the ratio is bounded as well. The Hindry--Silverman bound in the form of \cite[Theorem 2]{Sil} gives $H\gg\log|\Delta_{\min}|$.
For bounded minimal discriminant the bound on $L$ leaves finitely
many models. Northcott's theorem gives a uniform positive lower bound there.

For the height comparison, duplication on the $x$-line is given by
the homogenizations to degree four of
$x^4-2Ax^2-8Bx+A^2$ and $4(x^3+Ax+B)$. Their coefficients and
nonzero resultant have logarithmic size $O(L)$. The resultant identity
and the triangle inequality bound the height change from four times
the original height by $O(L)$. Telescoping proves the comparison,
using the point at infinity on the projective line if needed.
\end{proof}

\newpage
\begin{proposition}\label{prop:mass}
Uniformly over all $E,P$ and $0<\eta<1$,
\[
 S_n=J_2(n)H+O\big((\eta n^2+(1+C_\eta)\tau(n))H\big)
      =(1+o(1))J_2(n)H .
\]
Here $\tau$ counts divisors and the first implied constant is absolute.
\end{proposition}
\begin{proof}
Put $x(nP)=a/b^2$, $y(nP)=c/b^3$ in lowest terms, so
$F(a,b^2)=c^2\ne0$. With $M=\max(|a|,b^2)$, the argument in
\cite[project 05, \texttt{HdiscDen}]{AAC}, keeping $\eta$ variable, gives
\[
 (2-\eta)\log M\le\log\rad(b^2c^2)+C_\eta L
  \le\log\rad b+\tfrac32\log M+O((1+C_\eta)L).
\]
Since $\log b\le(\log M)/2$, Lemma~\ref{lem:height} shows that both
$\log b$ and $\log\rad b$ equal $n^2H$ with error
$O((\eta n^2+1+C_\eta)H)$. The weight with multiplicities at primes
occurring twice or more is at most $2\log(b/\rad b)$. Removing primes
dividing $6\Delta$ from the radical costs $O(L)$.

At every remaining prime $p$, $p\mid B_n$ exactly when $nP$ reduces
to the origin. Thus the restricted radical sum is the divisor sum of the
weights for exact orders, counted once regardless of depth. M\"obius
inversion gives the asserted main term since
$\sum_{a\mid n}\mu(a)(n/a)^2=J_2(n)$, with error as stated since
$\sum_{a\mid n}(n/a)^2\le\zeta(2)n^2$. Discarding higher powers at the
final index costs at most the previous bound. Use $J_2(n)\ge n^2/\zeta(2)$
and let $\eta$ decrease after taking $n$ large.
\end{proof}

\noindent
For the quantitative version of~\eqref{eq:hyp} in~\cite{AAC}, take
$\eta=1/(t+1)$ and $C_\eta=9T_3(4+20000(t+2))$, with $T_0(x)=x$,
$T_{i+1}(x)=2^{T_i(x)}$. Choosing $t=\lfloor10^{-5}\log\log\log n\rfloor$
makes $C_\eta=n^{o(1)}$, giving relative error $O(1/\log\log\log n)$.

\section{Counting possible orders}\label{sec:count}
For $p>3$ let $\mathcal M_j(p)$ be the set of group sizes over $\F_p$
at the reduction of $j$, empty if $j$ is not $p$-integral.
There are at most six. Twists are parametrized by square classes,
or by fourth or sixth power classes at $1728$ or $0$. Put
\[
 U_j(n,X)=\sum_{3<p\le X}\log p\,
   \mathbf 1_{\{n\mid m\text{ for some }m\in\mathcal M_j(p)\}},
\]
where $p$ runs through primes. This single sum dominates
$S_n(p\le X)$ simultaneously for the whole family. Hasse's bound gives
$m\le4p$. By the divisor bound, for every $N$ and $X\ge3$,
\[
 \sum_{N\le n<2N}U_j(n,X)
 \le 6\sum_{3<p\le X}\log p\max_{m\le 4X}\tau(m)\ll X^{1+o(1)}
 .
\]

Take $X=(2N)^{3-\eps}$. At most $N^{1-\eps+o(1)}$ indices have
$U_j(n,X)>N^2/\log N$. Lemma~\ref{lem:height} gives $H\gg1$,
so Proposition~\ref{prop:mass} proves the first assertion of
Theorem~\ref{thm:main}. In fact, for an arbitrary list of $r_N$ rational
invariants in each block the same conclusion holds with
$r_N N^{1-\eps+o(1)}$ exceptions by a union bound. For example the list
can include all reduced fractions with numerator and denominator
bounded in absolute value by $N^a$ whenever $2a<\eps$.

\newpage
For the common set, on each dyadic block include all reduced fractions
of numerator and denominator bounded in absolute value by $\log N$.
With $T(y)=\max_{a\le y}\tau(a)$ take
\[
 X_N=\frac{N^3}{T(32N^3)(\log N)^6}=N^{3-o(1)}.
\]
The total possible weight over the list and block is
$O((\log N)^2 X_N T(32N^3))$. Delete indices where any entry costs
more than $N^2/\log N$. This removes $O(N/(\log N)^3)$ indices,
so their reciprocal sum converges. Each fixed $j$ eventually occurs,
and $X_N>(2N)^{3-\eps}$ eventually for every fixed $\eps>0$.

\subsection*{Divisors in a short multiplicative interval}
Let $D(m)=\sup_u\#\{d\mid m:e^u<d\le e^{u+1}\}$ be the
Erd\H{o}s--Hooley function. Where Pollack~\cite[Theorem 1.3]{Pollack} estimates the mean divisor
count, we need only the concentration in one interval.
We give the details because dependencies at the small division primes
can prevent a direct use of a multiplicative density.

\begin{proposition}\label{prop:delta}
Let $E_0/\Q$ be fixed without CM. For either sign, writing $a_p=p+1-\#E_0(\F_p)$ at good primes,
\[
 \sum_{p\le x}^{\rm good}D(p+1\pm a_p)
  \ll_{E_0} \frac{x}{\log x}(\log\log x)^{5/2}\qquad(x\ge 16).
\]
\end{proposition}

\begin{proof}
Let $\rho$ be the adelic representation. By Serre's open image
theorem~\cite{Ser}, its image is the full inverse image of its reduction
modulo some fixed $b$. Partition good primes away from $b$ according
to a conjugacy class $C$ at level $b$. Condition Haar probability on
that class. For $m_p=p+1\pm a_p$ let $q(d)$ be the conditional probability
that $\det(1\pm g)$ vanishes modulo $d$. This is multiplicative.
Indeed, first fix one representative modulo $b$. Its lifts are a product
of local cosets. The local probabilities do not change on conjugating
that representative, so averaging over $C$ preserves their product.

For $\ell\nmid b$ the local distribution is uniform in $\GL_2(\Z_\ell)$.
Counting nonzero fixed vectors over $\F_\ell$ gives
$q(\ell)=\ell^{-1}+O(\ell^{-2})$. The mean number is one by
transitivity, and a nontrivial fixed space has $\ell-1$ nonzero
vectors except at the identity, of probability $1/|\GL_2(\F_\ell)|$.
The sign is immaterial. For all $a\ge1$,
\begin{equation}\label{eq:local}
 q(\ell^a)\le (1+O(1/\ell))\ell^{-a}\quad(\ell\nmid b),
 \qquad q(\ell^a)\ll_b \ell^{-a}\quad(\ell\mid b).
\end{equation}
For a uniform additive matrix, translate by the identity and
condition on the minimum valuation $r$ in its first row. For $r<a$
the determinant test has probability $\ell^{r-a}$ conditional on this
row. The tail at $r\ge a$ has probability $\ell^{-2a}$. Summing gives
at most $\ell^{-a}(1+1/\ell)$. Restriction to invertible matrices costs
a factor $((1-1/\ell)(1-1/\ell^2))^{-1}$, and a fixed congruence costs
a bounded factor depending on $b$.

\newpage
Set $M=|C|\Li(x)/|\operatorname{im}\rho_b|$, where $\rho_b$ denotes
reduction modulo $b$. Effective Chebotarev~\cite{LO} with the Dedekind theorem of
Section~\ref{sec:inputs} gives
\begin{equation}\label{eq:cheb}
 \#\{p\le x:\rho_b(\mathrm{Frob}_p)\in C,\ d\mid m_p\}
   =M q(d)+O_{E_0,b}(M^{3/4})\qquad(d\le M^{1/100}),
\end{equation}
where the primes are as above. Work away from $p\mid d$ at level $bd$.
The extension has degree $r\le (bd)^4$, ramified only at primes
dividing $bd$ or of bad reduction. The different bound
$v_p(\mathrm{disc})\le r(1+v_p(r))$ at ramified primes gives
$\log|\mathrm{disc}|\ll_{E_0,b} r\log(2d)$.
Even summing the single-class error
$O(\sqrt x(\log|\mathrm{disc}|+r\log x))$ over at most $r$ classes
is sufficient. Restoring primes dividing $d$ costs $O(\log(2d))$.

Apply Chan, Koymans, Pagano and Sofos~\cite[Theorem 1.9]{CKPS} to the
sequence $m_p$ in this class with indicators of $p\le x$.
For clarity, \eqref{eq:cheb} gives Definition 1.6 with
$\theta=1/100$, $\xi=1/4$ for large $x$. The sequence is bounded
by $4x\ll M^2$ and the weights have divergent total.
Definition 1.1 follows from~\eqref{eq:local} and Mertens' product
formula, with $\kappa=1$, a sufficiently large fixed $B$ covering
the factors of $b$, and $\lambda_1=1$ with $\lambda_2$ large.
In particular the product over $w\le\ell<z$, $w>B$, of
$(1-q(\ell))^{-1}$ is at most $(\log z/\log w)(1+O(1/\log w))$.
Finally $D(ab')\le D(a)\tau(b')$ by grouping divisors according to
their part from $b'$, even without coprimality. Hence Definition 1.2
holds since $\tau(b')\le2^{\Omega(b')}$ and $\tau(b')\ll_\delta (b')^\delta$
for all $\delta>0$. The cited theorem gives
\[
 \sum_{p\le x,\ C} D(m_p)
 \ll M\prod_{B<\ell\le M}(1-q(\ell))\sum_{a\le M}D(a)q(a)
 \ll \frac{M}{\log M}\sum_{a\le M} D(a)q(a).
\]
By~\eqref{eq:local}, $a q(a)\le\prod_{\ell\mid a}(1+c_b/\ell)$.
Expand over squarefree $s\mid a$, then use the divisor inequality and
de la Bretèche--Tenenbaum~\cite[Theorem 1.1]{BT} by partial summation.
\[
 \sum_{a\le M}D(a)q(a)
 \le\sum_{s\ge1}\frac{\mu^2(s)c_b^{\omega(s)}\tau(s)}{s^2}
         \sum_{k\le M}\frac{D(k)}k
 \ll_b \log M(\log\log M)^{5/2}.
\]
The outer series converges. Summing over the fixed partition proves
the proposition.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
Fix $E_0$ with invariant $j$. Outside finitely many primes the only
two group sizes are $p+1\pm a_p$. As $\log 2<1$, the sum of $U_j(n,X)$
over the block is $O_j(X(\log\log X)^{5/2})$ by Proposition~\ref{prop:delta}.
Take $X$ the largest claimed cutoff there, increased to at least $N^2$.
The bound is $o(N^3)$. Removing $o(N)$ indices leaves $U_j=o(N^2)$
uniformly, by Markov's inequality at the square root of the normalized
mean. Combine dyadic blocks.
\end{proof}

\newpage
\section{A bound uniform in the curve}\label{sec:divisor}

The preceding density results fix $j$. Now let $d\mid n$. If the
reduction of $P$ has order $n$, it generates a subgroup containing
$\varphi(d)$ points of exact order $d$. We count them using prime
ideals in the fields of definition of the torsion points. Put
\[
 R_d=L+\log(2d),\qquad
 \mathcal X_n=\max_{d\mid n}\min\left\{
 n^2H\varphi(d),\left(\frac{n^2H\varphi(d)}{d^2R_d}\right)^2
 \right\}.
\]
Here $L=\log\max(2,|A|,|B|)$ measures the coefficients, as in
Section~\ref{sec:mass}. The cutoff $\mathcal X_n$ depends on $E,P$.

\begin{theorem}\label{thm:divisor}
For every positive function $G(n)\to\infty$,
\[
 S_n\big(p>\mathcal X_n/G(n)\big)=(1+o(1))J_2(n)H
\]
as $n\to\infty$, uniformly over all the curves and points on page one,
allowing $j$ to vary with $n$.
\end{theorem}

\noindent
In particular, if $n$ has a divisor $d=n^{\alpha+o(1)}$, $0<\alpha<1$,
we may use the cutoff
\[
 n^{\min(2+\alpha,\,4-2\alpha)-\eps}
\]
for any fixed $\eps>0$. Indeed $H\gg1$ and $R_d\ll H\log(2d)$
by Lemma~\ref{lem:height}, and $\varphi(d)=d^{1+o(1)}$.
Use $G(n)=\log(2n)$. Squares admit $\alpha=1/2$ and cubes
admit $\alpha=2/3$. The latter maximizes the exponent from this bound.
At a prime index the same method gives no gain in the exponent
over two for fixed data.

\subsection*{Orbits of torsion points}
For non-CM $E/\Q$ the number of Galois orbits of points of exact
order $d$ is bounded by an absolute constant. Indeed the Serre part
of \cite[project 07]{AAC} gives surjectivity on $E[\ell]$ for every
prime $\ell>2^{2^{161}}$, uniformly in the non-CM curve. Its hypothesis
on complex periods is automatic here. For the short equation the
invariants of the lattice are $g_2=-4A$, $g_3=-4B$, and its multipliers
are precisely the geometric endomorphisms under complex uniformization.
The injective parametrization by $\F_\ell^2$ in that statement covers
all $\ell$-torsion, so the asserted action is the usual surjectivity.

Zywina~\cite[Theorem 1.4 and Remark 1.6(i)]{Zyw} therefore gives an
absolute bound on the adelic index. The case $d=1$ is immediate.
For $d>1$ the full group
$\GL_2(\Z/d\Z)$ acts transitively on primitive vectors by completion
to a basis. Restricting to the Galois image gives at most the index
many orbits. For a single non-CM curve, Serre's open image theorem
alone would suffice with a curve-dependent constant.

\newpage
\begin{proof}[Proof of Theorem~\ref{thm:divisor}]
First suppose $E$ is non-CM. For $d\mid n$ choose one point $T_i$
from each Galois orbit of exact order $d$ and set $K_i=\Q(T_i)$,
using both coordinates, with $\Q(O)=\Q$. The degrees $r_i$ sum to
$J_2(d)\le d^2$. We claim that for $X\ge2$,
\begin{equation}\label{eq:pointfield}
 S_n(p\le X)\ll \log(2d)+
 \frac{X+d^2 R_d\sqrt X}{\varphi(d)}
\end{equation}
with an absolute constant.

Indeed primes dividing $d$ cost at most $\log d$. At any remaining
counted prime, the reduction of $(n/d)P$ has order $d$. The generators of its cyclic subgroup
give $\varphi(d)$ distinct rational points of exact order $d$ over
$\F_p$. Since $p\nmid d\Delta$, reduction identifies the geometric
$d$-torsion with that in the special fibre, equivariantly for Frobenius.
On the orbit of $T_i$ the fixed points of Frobenius correspond to
degree-one primes of $K_i$ above $p$, by the cycle decomposition on
embeddings. Isomorphic fields from different orbits are counted
separately. Thus each $\log p$ is counted at least $\varphi(d)$ times
in $\sum_i\psi_{K_i}(X)$, where $\psi_K$ sums the von Mangoldt
function of ideals of norm at most $X$.

Write $D_F$ for the absolute discriminant of $F$. The Galois extension
$M=\Q(E[d])$ has degree $r\le d^4$ and ramifies only at primes
dividing $d\Delta$. The local different bound used in
\eqref{eq:cheb} and the relative discriminant formula give
\[
 \frac{\log D_{K_i}}{r_i}\le\frac{\log D_M}{r}
 \le \log\rad|d\Delta|+\log r\ll R_d .
\]
By the smoothed prime ideal theorem of Greni\'e and Molteni
\cite[Theorem 1.1]{GM}, using Section~\ref{sec:inputs},
\[
 \psi_K(X)\le\frac1X\int_0^{2X}\psi_K(t)\,dt
 \ll X+\sqrt X\big(\log D_K+[K:\Q]\big).
\]
The first inequality uses monotonicity. The term $[K:\Q]\log(2X)$
after division by $X$ is absorbed by the square-root error.
Summing the main terms uses
the bounded number of orbits, and summing the errors uses their total
degree. This proves~\eqref{eq:pointfield}.

Take a maximizing $d$ and $X=\mathcal X_n/G(n)$. For $X<2$ the small
sum vanishes. Otherwise the two terms of the fraction in
\eqref{eq:pointfield} are $\ll n^2H/G(n)$ and
$\ll n^2H/\sqrt{G(n)}$, respectively. Proposition~\ref{prop:mass}
finishes this case.

For CM curves, $\mathcal X_n\le n^2H\varphi(n)$ since $d\mid n$.
Use Theorem~\ref{thm:cm} with $G$ reduced to at most $\sqrt{\log n}$
so that its ordinary cutoff exceeds its supersingular cutoff for
large $n$. There are only finitely many rational CM invariants,
so the errors are uniform here too.
\end{proof}

\newpage
\subsection*{One set for every rational elliptic curve}
Write $P^+(n)$ for the largest prime factor of $n>1$. We can
describe a large set of indices for which the cutoff works even
when both the curve and the point are chosen after the index.

\begin{corollary}\label{cor:all}
Let $F(n)\to\infty$ with $\log F(n)=o(\log n)$. Uniformly over
all $E,P$, as $n\to\infty$ through the indices satisfying
$P^+(n)\le n/F(n)^2$,
\[
 S_n(p>n^2F(n))=(1+o(1))J_2(n)H.
\]
These indices have density one. In $[N,2N)$ the number omitted is
$O(N\log F_N/\log N)$, where $F_N=\max_{N\le n<2N}F(n)$.

For $0<a\le2/5$ and fixed $\eps>0$, the cutoff $n^{2+a-\eps}$
works uniformly on $P^+(n)\le n^{1-a/2}$, a set of natural
density $1+\log(1-a/2)$.
\end{corollary}
\begin{proof}
Put $T=F(n)^2$. For large $n$ we have $T^2\le\sqrt n$.
If $P^+(n)>\sqrt n$, take $d=n/P^+(n)$. Otherwise use any
prime factor at least $T$ or, if none exists, multiply prime
factors with multiplicity until the product first reaches $T$.
In every case $T\le d\le\sqrt n$. In Theorem~\ref{thm:divisor}
the two quantities for this $d$ are at least constant multiples of
$n^2d^{3/4}$ and $n^4/(d^{5/2}\log^2(2n))$, using
$\varphi(d)\gg d^{3/4}$ and $R_d\ll H\log(2d)$.
The second is $\gg n^{11/4}/\log^2(2n)$. Take $G=F^{1/3}$. Then
\[
 \frac{\mathcal X_n}{G n^2 F}\gg
 \min\left\{F^{1/6},\frac{n^{3/4}}{F^{4/3}\log^2(2n)}\right\}
 \longrightarrow\infty.
\]
Theorem~\ref{thm:divisor} and monotonicity give the first assertion.
Every omitted $n$ is $mp$ with $p$
prime and $m<F_N^2$. Summing $\pi(2N/m)\ll N/(m\log N)$ over
these $m$ gives the stated bound.

For the second assertion there is a divisor in $[n^a,n^{1-a/2}]$.
Use a prime factor there if possible. Otherwise every prime factor
is smaller than $n^a$, and the first product reaching $n^a$ is
below $n^{2a}\le n^{1-a/2}$. The two terms defining $\mathcal X_n$
are both at least $n^{2+a-o(1)}$ by the same estimates with
$\varphi(d)=d^{1+o(1)}$. Take $G=\log(2n)$.

For $1/2<b<1$ the fraction of integers up to $x$ with a prime
factor above $x^b$ is
$\sum_{x^b<p\le x}\lfloor x/p\rfloor/x=-\log b+o(1)$
by uniqueness of that factor and Mertens' theorem. Replacing
$x^b$ by $n^b$ gives the same limit by restricting to
$x^{1-\delta}<n\le x$ and letting $\delta\downarrow0$.
Take $b=1-a/2$.
\end{proof}

\noindent
Thus $n^{12/5-\eps}$ works on a set of density $1+\log(4/5)$,
about $77.7\%$. For $F(n)=(\log n)^A$, $A>0$ fixed,
the first assertion omits $O_A(N\log\log N/\log N)$ indices per block.

\newpage
\section{Ordinary and supersingular primes}\label{sec:cm}
We prove Theorem~\ref{thm:cm}. Fix once and for all the rational CM
invariant $j$. Put $\OO=\OO_K$ and $\mathcal R=\Z+f\OO$.
We use the standard CM and reduction theorems
\cite[Ch.~II]{AEC2} and \cite[Chs.~III, V, VII]{AEC}.
All endomorphisms are defined over $K$ because their action on a differential
defined over $\Q$ embeds the endomorphism ring in $K$ and commutes
with Galois action. Their degrees are absolute norms. At good reduction
they specialize injectively over the algebraic residue field.
For ordinary reduction the endomorphism algebra there is quadratic,
hence identified with $K$ by specialization. Frobenius corresponds to
some $\pi\in\OO$ of norm $p$.

For each counted ordinary prime choose a place above it in $K$ and let
$I_p\subset\mathcal R$ annihilate $\bar P$ there, meaning
$I_p=\{a\in\mathcal R:[a]\bar P=O\}$. Set
\[
 \fa_p=I_p\OO,\qquad \fb_p=(n)\fa_p^{-1},\qquad d_p=\Nm\fb_p.
\]
Since $n\in I_p$, both ideals are integral and $\Nm\fa_p=n^2/d_p$.
Moreover $f\fa_p\subset I_p$ and $f(\pi-1)\in I_p$ since Frobenius
fixes $\bar P$. This avoids any invertibility requirement on $I_p$.

\begin{lemma}\label{lem:cost}
With the sum over counted ordinary primes of order $n$,
\[
 \sum_p (\log p)\log d_p
  \ll_j n^2H\, W(n),\qquad W(n)=\sum_{\ell\mid n}\frac{\log\ell}{\ell-1}.
\]
One has $W(n)\ll\log\log(3n)$ and $\sum_{n\le N} W(n)\ll N$.
\end{lemma}
\begin{proof}
Fix $\fq^a\mid(n)$, where $\fq$ is a prime ideal of $\OO$.
If $\fq^a\mid\fb_p$, then $f(n)\fq^{-a}\subseteq f\fa_p\subseteq I_p$.
Choose one nonzero $z\in f(n)\fq^{-a}$ of norm
$\ll_j n^2/\Nm(\fq)^a$ by Minkowski's theorem, since the covolume
of an ideal is its norm times the covolume of $\OO$.
Then $[z]P\ne O$ reduces to the origin at each of the chosen places.
Since these places lie over distinct rational primes, the sum of $\log p$ is at most
$[K:\Q]h(x([z]P))/2$. Indeed the pole has order at least two
at each such place. Lemma~\ref{lem:height} and
$\hh([z]P)=|\Nm_{K/\Q}z|H$ give $O_j(n^2H/\Nm(\fq)^a)$.
Multiply by $\log\Nm\fq$ and sum first over $a$ and then over
$\fq$ above $\ell\mid n$. This gives the first assertion.
For the second split at $\log(3n)$ and use Mertens' estimate below it,
and $\sum_{\ell\mid n}\log\ell\le\log n$ above it. The mean follows
by summing $\sum_\ell\log\ell/(\ell(\ell-1))$.
\end{proof}

\noindent
The logarithmic moment controls the weight lost by discarding all large
$d_p$ at once, even when $n$ has many split prime factors.

\newpage
\subsection*{The ordinary contribution}
Let $Y\ge2$, $X\ge n^3$. For each possible $\fb=\fb_p$ of norm
$d\le Y$, set $\fa=(n)\fb^{-1}$ and
$\mathfrak m=\fa/\gcd(\fa,(f))$. Then $\pi\equiv1\pmod{\mathfrak m}$ and
\[
 n^2/(f^2d)\le\Nm\mathfrak m\le n^2,\qquad
 \Phi_K(\mathfrak m)\ge\Nm\mathfrak m\,(\varphi(n)/n)^2,
\]
where $\Phi_K$ counts units modulo an ideal. The second bound uses
$\mathfrak m\mid(n)$ and at most two prime ideals above each rational prime.
As in the CM sieve of~\cite[Lemma 11.5]{PM}, we use the number-field Brun--Titchmarsh theorem. By
\cite[Proposition 2.4]{Pollack}, applied to the identity ray class
containing $(\pi)$, the sum of $\log p$ for this
$\fb$ and $p\le X$ is
\[
 \ll_K\frac{X\log X}{\Phi_K(\mathfrak m)\log(X/\Nm\mathfrak m)}
 \ll_j \frac{Xd}{n^2}\left(\frac n{\varphi(n)}\right)^2 .
\]
Here the ray class number is $\gg_K\Phi_K(\mathfrak m)$ since the units
are finite. There are at most $\tau(d)$ ideals of norm $d$. Bounding
$\sum_{d\le Y}d\tau(d)\ll Y^3$ and using Lemma~\ref{lem:cost} on the
tail gives
\begin{equation}\label{eq:cost}
 \frac{S_n^{\mathrm{ord}}(p\le X)}{n^2H}
 \ll_j \frac{W(n)}{\log Y}
 +\frac{X}{n^4H}\left(\frac n{\varphi(n)}\right)^2Y^3 .
\end{equation}
In both cutoffs of Theorem~\ref{thm:cm} we may cap $G$ at $\sqrt{\log n}$
by monotonicity. For its first assertion take $X=n^4H/(\log n)^G$,
$Y=(\log n)^{G/6}$. Since $H\gg1$ and
$n/\varphi(n)\ll\log\log(3n)$, the bound tends to zero uniformly.

\subsection*{The supersingular contribution and density one}
At $p>3$ supersingular reduction has trace zero, so $n\mid p+1$.
For $Z\ge n^{3/2}$ the ordinary integer Brun--Titchmarsh inequality gives
\[
 S_n^{\mathrm{ss}}(p\le Z)\ll Z/\varphi(n).
\]
Taking $Z=n^2\varphi(n)H/G(n)$ proves the first assertion. To deduce
the all-index cubic statement take, for example, $G(n)=\log\log(3n)$.

For the density-one version cap $G$ as above and take
$X=n^4 H/G$, $Y=G^{1/6}$, $Z=n^3H/G$. Both $W(n)$ and
$n/\varphi(n)=\sum_{a\mid n}\mu^2(a)/\varphi(a)$ have bounded means,
the latter by convergence of $\sum_a\mu^2(a)/(a\varphi(a))$.
Outside a density-zero set both are at most $\sqrt{\log G(n)}$,
by Markov's inequality on dyadic blocks with the infimum of $G$
on each block. Now~\eqref{eq:cost} and the supersingular bound are
$o(n^2H)$ in unnormalized weight. Proposition~\ref{prop:mass}
proves Theorem~\ref{thm:cm}.\hfill$\square$

\newpage
\section{Forcing ordinary reduction}\label{sec:force}
Fix $D>1$ as in Theorem~\ref{thm:force}. For $\ell\mid D$ the action
of $\mathcal R/\ell\mathcal R\simeq\F_\ell\times\F_\ell$ on $E[\ell]$
gives two lines. Indeed both idempotents act nontrivially since an
endomorphism killing $E[\ell]$ factors through $[\ell]$.
Galois preserves the unordered pair. Call a point $T$ of exact order $D$
selected if $[D/\ell]T$ lies on one of these lines for some $\ell\mid D$. This condition is invariant under unit multiples.
The fraction of selected points is
\[
 \lambda_D=1-\prod_{\ell\mid D}
 \left(1-\frac{2(\ell-1)}{\ell^2-1}\right)
 =1-\prod_{\ell\mid D}\frac{\ell-1}{\ell+1}.
\]

\begin{lemma}\label{lem:partition}
Among good $p\nmid 6D$ where $kP$ has reduction of exact order $D$,
the sum of $\log p$ over selected reductions is
$(\lambda_D J_2(D)+o_D(1))k^2H$, uniformly as $k\to\infty$.
\end{lemma}
\begin{proof}
For fixed $a\mid D$ the sum over primes where $akP$ reduces to zero
is $(a^2+o_D(1))k^2H$, by the radical estimate in the proof of
Proposition~\ref{prop:mass}. Inversion gives total
$(J_2(D)+o_D(1))k^2H$ at exact order $D$.

For either part of the partition take one factor $X-x(T)Y$ per
pair $\{T,-T\}$ in it. Their product is rational by Galois invariance,
of degree $r$ equal to half the number of points. Its coefficients
have projective height $O_D(L)$ by Lemma~\ref{lem:height} for torsion
and the elementary product height bound. Clear denominators to
a primitive integral form. At $p\nmid6D\Delta$ the nonzero
$D$-torsion reduces injectively and its $x$-coordinates are integral.
Thus the monic product is integral at $p$, and clearing denominators
preserves its roots there. Since $p\nmid B_k$ here, every prime in this part divides the
nonzero integer obtained at $(a_k,B_k^2)$, of log absolute value at
most $2rk^2H+O_D(H)$. The two leading upper bounds add to the main term
just proved. Subtraction gives the assertion.
\end{proof}

\noindent
Outside primes ramified in $K$, selected reductions are ordinary. Indeed at a supersingular
prime $p>3$ the Frobenius $\pi$ has square $-p$. It must act by
conjugation on the specialized CM field. If it commuted with that
field, it would belong to it by the centralizer theorem in the
quaternion endomorphism algebra, forcing $K=\Q(\sqrt{-p})$.
We may omit the finitely many $p$ ramified in $K$, at cost $O_j(1)$.
Frobenius normalizes the field by Galois equivariance, and conjugation
exchanges the two lines. A nonzero rational reduction in either line
cannot be fixed by this permutation.

\newpage
\begin{proof}[Proof of Theorem~\ref{thm:force}]
Let $A(k)$ be the selected sum of Lemma~\ref{lem:partition} and
$T(k)$ its part where $P$ itself has order $Dk$. Exclude the same
finite set of ramified primes throughout. A reduction of $P$ of order
$m$ gives $kP$ order $D$ precisely when $m=Dr$, $r\mid k$ and
$(k/r,D)=1$. Selection is unchanged on replacing $kP$ by $rP$.
Consequently
\[
 A(k)=\sum_{\substack{a\mid k\\(a,D)=1}} T(k/a),\qquad
 T(k)=\sum_{\substack{a\mid k\\(a,D)=1}}\mu(a) A(k/a).
\]
For fixed $D$ the lemma and its proof give $A(u)\ll_D u^2H$ for
all $u$. Truncating the inverse sum at $a\le M$ therefore costs
$O_D(k^2H/M)$, uniformly. Let $k$ tend to infinity and then $M$.
The main term is
\[
 \lambda_D J_2(D)k^2H\prod_{\ell\mid k,\ \ell\nmid D}(1-\ell^{-2})
   =\lambda_D J_2(Dk)H .
\]
At $n=Dk$ the weight lost to higher powers is $o(n^2H)$ by the proof of
Proposition~\ref{prop:mass}. The ordinary small-prime estimate
\eqref{eq:cost} removes another $o(n^2H)$. Thus the selected simple primes above the cutoff contribute exactly
$(\lambda_D+o(1))J_2(n)H$.
Finally the split primes have divergent reciprocal sum by Dirichlet's
theorem on progressions in its prime harmonic form, proving the last
assertion. The case $D=1$ is immediate.
\end{proof}

\subsection*{Ordinary primes at almost every order}
Given any positive $F(n),G(n)\to\infty$, on a set of natural density
one, uniformly at the fixed CM invariant,
\[
 S_n^{\rm ord}(p>n^4H/G(n))\ge J_2(n)H/F(n).
\]
Indeed for $\rho>0$ choose finitely many eligible split primes
whose multiples cover a set of density above $1-\rho$. This is
possible by divergence of the split prime reciprocal sum and the
Chinese remainder theorem. On that union use the smallest of the
finitely many positive shares $2/(\ell+1)$ for $D=\ell$.
Intersect with the density-one set of Theorem~\ref{thm:cm}, where
the ordinary loss below the new cutoff is $o(n^2H)$. The failure
set has upper density at most $\rho$ for every $\rho>0$.

\subsection*{An example and a limitation}
For $j=1728$ the split primes $5,13,17$ give $D=1105$. The proportion
in Theorem~\ref{thm:force} is then
\[
 1-\frac46\cdot\frac{12}{14}\cdot\frac{16}{18}=\frac{31}{63}.
\]
It applies at every sufficiently large multiple of $1105$, including
those with additional powers of the three primes. The formula measures
only the contribution forced by the chosen lines. The complement may
also contain ordinary primes. In particular the argument gives no
upper bound of $32/63$ for the total ordinary proportion.

The supersingular restriction comes from our counting argument. At ordinary reduction the Frobenius
congruence is in a quadratic order and its modulus typically has
norm close to $n^2$ in the weighted sense of Lemma~\ref{lem:cost}.
At supersingular reduction the congruence $p\equiv-1\bmod n$ alone
costs only a factor of order $\varphi(n)$ in the prime count.
This leaves the quartic cutoff for the full weight at every index open.

\newpage
\subsection*{Comparison at fixed CM data}
For fixed $E,P$ the fraction in Theorem~\ref{thm:force} can also
be recovered from earlier ideal methods. We give the comparison
to distinguish this fraction from the uniform size estimate.
Streng~\cite[Corollary 3.9 and Theorem 3.21]{Str} controls the
denominators of CM multiples. Pineda Montoya~\cite[Corollary 10.8]{PM}
uses inclusion and exclusion on annihilator conditions. At a split
prime $\ell\mid D$ the two tests at level $n$ divide $(n)$ by one
of the two prime ideals above $\ell$. For the complement of the
selection, both tests must fail. Their local factor in the weight is
\[
 1-2/\ell+1/\ell^2=(1-1/\ell)^2,
\]
in place of $1-1/\ell^2$. To see this, a single division gives an ideal
of index $n^2/\ell$ and both divisions together give index
$n^2/\ell^2$. At the other primes one tests just $(n/\ell)$.
All these ideals are invertible since only the split tests require
division by a nonrational factor prime to the conductor. The order
has class number one. For a generator of such an ideal the denominator
weight with multiplicity, normalized over the CM field, is its index
times $H$ up to $O_{E,P}(n^{1/2})$, by the cited estimates.
This error is harmless even after summing over at most $4^{\omega(n)}$
subsets, where $\omega(n)$ counts distinct prime divisors.
Intersections use the
sum of the corresponding ideals. At each prime the minimum of
the two depths gives the depth for this sum, by stability of the
formal filtration under endomorphisms. Inclusion and exclusion at
each depth therefore leaves at most the initial depth. Primes
dividing $n$ cost at most $\log n$ at depth one.
Higher depths at $nP$ have
negligible weight by the proof of Proposition~\ref{prop:mass}.
Thus the complementary fraction is
$\prod_{\ell\mid D}(\ell-1)/(\ell+1)$. Our partition uses only
rational factors and the uniform height comparison.

For fixed CM data, under $H_{\Q}$ of (10.1), Pineda
Montoya~\cite[Theorem 10.1 and Corollary 11.6]{PM} obtains, for
each fixed $r$ and all sufficiently large $M$, at least $r$
admissible primes of order $c_rM$ above a constant times $V(M)^2$,
where $V(M)=|(\mathcal R/M\mathcal R)^\times|$. The lower bound for
the logarithmic weight persists there. Under (T) or (Q) of
Hypothesis 11.1, his Theorem 11.2 gives the simple weight at each
invertible ideal, and Theorem 11.7 gives many large witnesses for
almost every multiplier simultaneously for all levels.
See also Corollary 11.8 and Proposition 11.9 there
for consequences under qualitative rational $abc$. Theorems
\ref{thm:cm} and~\ref{thm:force} here measure a share of the full
$J_2(n)H$ at one order and allow the data to vary. They give no
matching estimate for the number of such primes.

\subsection*{The scope of the size bounds}
Our upper estimates count possible orders of reduction. Most of
these orders need never occur for the chosen point. The bounds do
not imply optimality of the exponents, or show that the
supersingular contribution is large. At an inert prime index in the
CM case, for example, the split-line argument forces no share at all.

\newpage
\section{External theorems and scope}\label{sec:inputs}
We cite three theorems from the Lean development of Alpöge,
Anonymous and Claude~\cite{AAC}. Sutherland records the checks for
the \href{https://math.mit.edu/~drew/alpoge-anon-claude/}{announced results}
and the \href{https://math.mit.edu/~drew/alpoge-anon-claude/further/index.html}{further theorems}.
The following specializations and the arguments of this paper are
ordinary mathematical deductions.

\paragraph{The cubic inequality.}
The project 05 theorem \texttt{explicitInequalitiesArithmetic} proves
\texttt{CastRingHomSeparableCondition\_8} with a specified exponent
function $M$. For $f\in\Z[X]$ of degree $q$, separable over $\Q$,
integers $U\ge2$ bounding all absolute coefficients, $t\ge0$ integral,
and coprime $a,b\in\Z$, set
$F_f(a,b)=\sum_{i=0}^q f_i a^i b^{q-i}$. If $bF_f(a,b)\ne0$, it gives
\[
 \max(|a|,|b|)^{q-1-1/(t+1)}
 \le U^{M(q,t)}\rad|bF_f(a,b)|.
\]
Here $M(q,t)=3qT_3(4(1+50(q+7)^2(t+2)))$ in the notation of
Section~\ref{sec:mass}. Take $f=X^3+AX+B$, $U=\max(2,|A|,|B|)$
and $1/(t+1)\le\eta$. The discriminant is nonzero. Taking logs
gives~\eqref{eq:hyp} with $C_\eta=M(3,t)$. The checked
\href{\acroot/further/bridges/EllipticPrimitiveDivisorsProved.lean}{primitive divisor proof}
uses this theorem via a lemma specializing to $t=15$.
We use the preceding theorem with $t$ free.

\paragraph{Dedekind zeta functions.}
The \href{\acroot/projects/14-l-function-zeros/src/Statements/ExtendedRiemannHypothesisProvedB.lean}{project 14 proof}
of \href{\acroot/statements/ExtendedRiemannHypothesis.lean}{the extended Riemann hypothesis}
gives, for every number field $F$, an entire function equal to
$(s-1)\zeta_F(s)$ on $\Re s>1$ whose zeros in $\Re s>0$ lie
on $\Re s=1/2$. Indeed the series used there counts integral ideals
of each positive norm. Uniqueness of continuation gives the Dedekind
GRH used in Proposition~\ref{prop:delta} and Theorem~\ref{thm:divisor}.
Neither application requires Artin holomorphy.

\paragraph{Uniformity of the Galois image.}
The proof of Theorem~\ref{thm:divisor} uses the first conjunct of the
\href{\acroot/further/statements/SerreUniformityAndFreyMazur.lean}{project 07 statement},
via its \href{\acroot/further/bridges/SerreUniformityAndFreyMazurProved.lean}{proof}.
The two integer parameters satisfy $k=12\cdot5+90=150$, $l=k+11=161$.
Section~\ref{sec:divisor} explains how the period condition and the
action in that statement identify the usual mod-$\ell$ result.
Of the three results, the elementary part of Theorem~\ref{thm:main}
and both CM theorems require only the cubic inequality.


\newpage
\begingroup
\small
\begin{thebibliography}{99}
\setlength\itemsep{3pt}
\bibitem{AY} A. Akbary and S. Yazdani,
\href{https://arxiv.org/abs/1505.06500}{On the greatest prime factor of some divisibility sequences},
arXiv:1505.06500 (2015).
\bibitem{AAC} L. Alpöge, Anonymous and Claude,
\href{https://github.com/AndrewVSutherland/alpoge-anon-claude/tree/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14}{Lean proofs, readable edition by A. V. Sutherland},
revision \texttt{91ea0fd9} (2026).
See \href{\acroot/further/statements/EllipticPrimitiveDivisors.lean}{EllipticPrimitiveDivisors},
\href{\acroot/projects/05-szpiro-fueter-polya-faltings-cosets/src/P/DiophantineApplications/ExplicitConsequences/MultiplesSquaresAndPowers.lean}{MultiplesSquaresAndPowers},
\href{\acroot/projects/05-szpiro-fueter-polya-faltings-cosets/src/P/DiophantineApplications/PolynomialValueRadicals/CastRingHomSeparableCondition2.lean}{the polynomial inequality}
and
\href{\acroot/projects/05-szpiro-fueter-polya-faltings-cosets/src/P/SzpiroConjecture/DiophantineCorollaries/HdiscDen.lean}{the denominator argument}.
\bibitem{BT} R. de la Bretèche and G. Tenenbaum,
\href{https://tenenb.perso.math.cnrs.fr/PPP/MeanDeltaUp.pdf}{Note on the mean value of the Erdős--Hooley Delta-function},
\emph{Acta Arith.} \textbf{219} (2025), 379--394.
\bibitem{CKPS} S. Chan, P. Koymans, C. Pagano and E. Sofos,
\href{https://arxiv.org/abs/2402.08710v2}{Averages of multiplicative functions along equidistributed sequences},
arXiv:2402.08710v2 (2024).
\bibitem{GM} L. Grenié and G. Molteni,
\href{https://doi.org/10.1090/mcom3039}{Explicit smoothed prime ideals theorems under GRH},
\emph{Math. Comp.} \textbf{85} (2016), 1875--1899.
\bibitem{KM} U. Kühn and J. S. Müller,
\href{https://arxiv.org/abs/1210.6543}{A height inequality for rational points on elliptic curves implied by the abc-conjecture},
arXiv:1210.6543.
\bibitem{LO} J. C. Lagarias and A. M. Odlyzko,
Effective versions of the Chebotarev density theorem, in
\emph{Algebraic Number Fields: L-functions and Galois Properties},
Academic Press (1977), 409--464.
\bibitem{OAI} OpenAI,
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/The-abc-conjecture-December-11-2026/paper.pdf}{The abc conjecture},
11 December 2026, Theorem B.
\bibitem{PM} S. Pineda Montoya,
\href{https://hexagonmath.org/pdf/2612.02755v1}{A logarithmic lower bound for elliptic non-Wieferich primes by complex multiplication},
Hexagon 2612.02755v1 (2026).
\bibitem{Pollack} P. Pollack,
\href{https://www.pollack-math.net/titchmarsh-final.pdf}{A Titchmarsh divisor problem for elliptic curves},
\emph{Math. Proc. Cambridge Philos. Soc.} \textbf{160} (2016), 167--189.
\bibitem{Ser} J.-P. Serre, Propriétés galoisiennes des points d'ordre fini des courbes elliptiques,
\emph{Invent. Math.} \textbf{15} (1972), 259--331.
\bibitem{AEC} J. H. Silverman, \emph{The Arithmetic of Elliptic Curves},
second ed., Graduate Texts in Mathematics 106, Springer (2009).
\bibitem{AEC2} J. H. Silverman, \emph{Advanced Topics in the Arithmetic of Elliptic Curves},
Graduate Texts in Mathematics 151, Springer (1994).
\bibitem{Sil} C. Petsche,
\href{https://nyjm.albany.edu/j/2006/12-16v.pdf}{Small rational points on elliptic curves over number fields},
\emph{New York J. Math.} \textbf{12} (2006), 257--268.
\bibitem{Str} M. Streng, Divisibility sequences for elliptic curves with complex multiplication,
\emph{Algebra Number Theory} \textbf{2} (2008), 183--208.
\bibitem{Ya} Yaroslav,
\href{https://hexagonmath.org/pdf/2612.02656v1}{New primes in translated elliptic sequences},
Hexagon 2612.02656v1 (2026).
\bibitem{Zyw} D. Zywina,
\href{https://pi.math.cornell.edu/~zywina/papers/PossibleIndices.pdf}{Possible indices for the Galois image of elliptic curves over $\Q$},
Theorem 1.4 and Remark 1.6(i).
\end{thebibliography}
\endgroup
\end{document}